\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}
\usepackage[margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\ind}{\mathbf 1}
\newcommand{\K}{\mathbb K}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\dist}{dist}
\numberwithin{equation}{section}
\title[A rich Schur subspace of $L_1$]{A rich subspace of $L_1$ with the Schur property}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{December 2026}
\begin{document}
\begin{abstract}
We construct a closed rich subspace of $L_1[0,1]$ with the Schur
property, answering a question of Pe{\l}czy\'nski. Every PP-rich
subspace of $L_1[0,1]$ contains an isomorphic copy of $\ell_2$.
Thus the quotient map associated with our subspace is narrow but
not PP-narrow. More precisely, for each $0<\varepsilon<1$ we can
choose the subspace so that every function of modulus one has
distance at least $1-\varepsilon$ from it.
\end{abstract}
\maketitle

\section{Introduction}

Let $L_1=L_1([0,1],\mu,\K)$, where $\mu$ is Lebesgue measure and
$\K=\mathbb R$ or $\mathbb C$. We write $B_X$ and $S_X$ for the
closed unit ball and the unit sphere of a Banach space $X$.
A slice of $B_X$ is a nonempty set of the form
$\{w\in B_X:\operatorname{Re}\varphi(w)>\alpha\}$, where
$\varphi\in S_{X^*}$ and $\alpha\in\mathbb R$.

We recall two notions of narrowness \cite{KSW,KKW,PP}.
Let $Z$ be a Banach space and let $T\colon L_1\to Z$ be a bounded
linear operator.
\begin{enumerate}
\item[(i)] $T$ is \emph{narrow} if for all $x,y\in S_{L_1}$,
every slice $S$ of $B_{L_1}$ containing $y$ and every $\delta>0$,
there is $v\in S$ such that
\[
  \norm{x+v}_1>2-\delta,\qquad \norm{T(y-v)}<\delta .
\]
\item[(ii)] $T$ is \emph{PP-narrow} if for every measurable set $A$
of positive measure and every $\delta>0$ there is a measurable
partition $A=B\sqcup C$ such that
\[
   \mu(B)=\mu(C),\qquad \norm{T(\ind_B-\ind_C)}<\delta .
\]
\end{enumerate}
A closed subspace $Y\subseteq L_1$ is \emph{rich} if the quotient map
$q_Y\colon L_1\to L_1/Y$ is narrow and \emph{PP-rich} if $q_Y$ is
PP-narrow. Recall that $Y$ has the \emph{Schur property} if
every weakly null sequence in $Y$ converges to zero in norm.

Kadets and Werner \cite{KW} used a modification of the
Bourgain--Rosenthal construction \cite{BR} to obtain a subspace of
$L_1$ with both the Schur and the Daugavet properties.
As observed in \cite[Section~5]{KKW}, that subspace is not rich in $L_1$.
Pe{\l}czy\'nski asked whether a rich subspace of $L_1$ can have the
Schur property \cite[Section~5, Question~(1)]{KKW}.

\begin{theorem}\label{main}
For every $0<\varepsilon<1$ there is an infinite-dimensional closed
rich subspace $Y$ of $L_1$ with the Schur property such that
\[
  \inf\{\norm{q_Y s}:s\in L_1,\ |s|=1\ \text{a.e.}\}
       \ge 1-\varepsilon .
\]
\end{theorem}

The estimate in Theorem~\ref{main} rules out PP-narrowness by
taking $A=[0,1]$ in~(ii). The Schur property alone gives the same
conclusion for the quotient map of any closed subspace of $L_1$, which was proved in the thesis
\cite[Theorem~5.7]{HamadThesis}. The following is a strengthening
\begin{lemma}\label{pp}
Every PP-rich subspace of $L_1$ contains an isomorphic copy of
$\ell_2$. In particular, it fails the Schur property.
\end{lemma}
\begin{proof}
Let $Y$ be PP-rich. We construct independent symmetric signs
$(r_n)_{n\ge1}$ and $y_n\in Y$ with
$\norm{r_n-y_n}_1<2^{-n-3}$.
Start with $\mathcal P_0=\{[0,1]\}$. Given the partition
$\mathcal P_{n-1}$, split each $A\in\mathcal P_{n-1}$ into two
sets $A^+$ and $A^-$ of equal measure so that
\[
 \norm{q_Y(\ind_{A^+}-\ind_{A^-})}<2^{-n-3}\mu(A).
\]
Let $\mathcal P_n$ consist of all these halves and put
\[
 r_n=\sum_{A\in\mathcal P_{n-1}}(\ind_{A^+}-\ind_{A^-}).
\]
Each prescribed sequence of $n$ signs occurs on one atom of
$\mathcal P_n$, of measure $2^{-n}$. This proves independence
and symmetry. Summing the quotient estimates gives
$\dist(r_n,Y)<2^{-n-3}$, so we can choose $y_n$ as required.

For a finitely supported scalar sequence $a=(a_j)$ put
$u=\sum_j a_jr_j$. Orthogonality gives $\norm u_2=\norm a_2$.
Since the products $r_ir_j$, $i<j$, form an orthonormal family
orthogonal to the constants, expanding $|u|^2$ gives
\[
 \norm u_4^4=\norm a_2^4+
  4\sum_{i<j}\bigl(\operatorname{Re}(a_i\overline{a_j})\bigr)^2
 \le 3\norm a_2^4 .
\]
H\"older's inequality $\norm u_2^3\le\norm u_1\norm u_4^2$
therefore yields $\norm a_2/\sqrt{3}\le\norm u_1\le\norm a_2$.
Moreover,
\[
 \left\|\sum_j a_j(y_j-r_j)\right\|_1
 \le \norm a_\infty\sum_{j=1}^\infty 2^{-j-3}
 \le \tfrac18\norm a_2 .
\]
Consequently
\[
 \left(\frac1{\sqrt{3}}-\frac18\right)\norm a_2
 \le\left\|\sum_j a_jy_j\right\|_1
 \le\frac98\norm a_2 .
\]
The map $e_j\mapsto y_j$ extends to an isomorphic embedding
of $\ell_2$ into $Y$. Thus $(y_j)$ is weakly null in $Y$ and
bounded away from zero in norm.
\end{proof}

\begin{corollary}\label{separation}
If $Y$ is a closed rich subspace of $L_1$ with the Schur property,
then $q_Y$ is narrow but not PP-narrow.
\end{corollary}
\begin{proof}
Richness gives narrowness of $q_Y$. If $q_Y$ were PP-narrow,
then $Y$ would be PP-rich, contrary to Lemma~\ref{pp}.
\end{proof}

Every PP-narrow operator on $L_1$ is narrow
\cite[Remark~6.6.2]{KMRW}. Theorem~\ref{main} and
Corollary~\ref{separation} show that the converse fails when
the target is allowed to be an arbitrary Banach space.
This answers \cite[Section~6.8, Question~(6.5)]{KMRW}.

\section{Construction and richness}

We shall use independent nonnegative random variables of mean one.
In each block the supports of the individual variables have small
measure, whereas their average approximates the constant one in
$L_1$. These two facts will give richness.

For $n\ge1$ put $k_n=4^n$ and $N_n=2^{k_n}$. In block $n$ we take
$N_n$ independent copies $p_{n,1},\ldots,p_{n,N_n}$ of a random
variable $p$ with law
\begin{equation}\label{law}
 \mu(p=2^j)=\frac{1}{k_n2^j}\quad(1\le j\le k_n),\qquad
 \mu(p=0)=1-\frac{1-2^{-k_n}}{k_n}.
\end{equation}
To realize all blocks on $[0,1]$, partition the binary digits of
$\omega\in[0,1]$ into consecutive strings indexed by $(n,i)$ in
lexicographic order. The string for $(n,i)$ has length $k_n+2n$.
Since each probability in \eqref{law} is a multiple of
$2^{-k_n-2n}$, we can define $p_{n,i}$ using only this string.
The variables are independent because the strings are disjoint.

Let $\F_0$ be trivial and let $\F_n$ be generated by all the
digits through the end of block $n$. Each $\F_n$ is finite, and
$\bigcup_n\F_n$ generates the Lebesgue $\sigma$-algebra modulo
null sets.

Writing $\bar p_n=N_n^{-1}\sum_{i=1}^{N_n}p_{n,i}$, we have
\begin{equation}\label{average}
 \E p=1,\quad \mu(p\ne0)<1/k_n,\quad
 \E p^2=\frac{2^{k_n+1}-2}{k_n},\quad
 \norm{\bar p_n-1}_2^2=\frac{\Var(p)}{N_n}\le\frac{2}{k_n}.
\end{equation}
For $m\ge1$ put
\begin{equation}\label{space}
 \begin{split}
 D_m&=\operatorname{span}
 \bigl\{a(p_{n,i}-1): n\ge m,\ 1\le i\le N_n,\
                  a\in L_1(\F_{n-1})\bigr\},\\
 Y_m&=\overline{D_m}^{\,L_1}.
 \end{split}
\end{equation}
Every element of $Y_m$ has mean zero. The functions $p_{n,1}-1$,
$n\ge m$, are nonzero and pairwise orthogonal in $L_2$, so $Y_m$
is infinite-dimensional.

\begin{proposition}\label{rich}
Each $Y_m$ is rich in $L_1$.
\end{proposition}
\begin{proof}
Fix $x,y\in S_{L_1}$, a slice $S$ containing $y$ and $\delta>0$.
Since the dyadic step functions are dense in $L_1$, we can choose
$u_n\in S_{L_1}\cap L_1(\F_{n-1})$ with $u_n\to y$ in $L_1$.
For $n\ge m$ set $v_i=u_np_{n,i}$, $1\le i\le N_n$. By independence
and positivity, $\norm{v_i}_1=1$. Also $v_i-u_n\in Y_m$ and
\[
 \left\|\frac1{N_n}\sum_{i=1}^{N_n}v_i-u_n\right\|_1
   =\norm{u_n}_1\norm{\bar p_n-1}_1\longrightarrow0 .
\]
Hence the average belongs to $S$ for all large $n$. At least one
$v_i$ then belongs to $S$, by the defining inequality of a slice.
For every $i$ we have
\[
 \norm{q_{Y_m}(y-v_i)}\le\norm{y-u_n}_1,\qquad
 \norm{x+v_i}_1\ge 2-2\int_{\{p_{n,i}\ne0\}} |x|\,d\mu .
\]
The integrals tend to zero uniformly in $i$ by absolute continuity
of the integral of $|x|$, since $\mu(p_{n,i}\ne0)<1/k_n$.
This proves the assertion.
\end{proof}

\section{Concentration of finite sums}

We show that every normalized $f\in D_m$ has at least half of its
mass, up to an error tending to zero with $m$, on a set of small
measure. We first estimate a single increment.
By \eqref{law}, each nonzero value of $p$ contributes exactly
$1/k_n$ to $\E p$. We use the largest $n$ values to control
the variance of the truncated increment. We write
$\Var(U)=\E|U-\E U|^2$ over either scalar field.

\begin{lemma}\label{cut}
Fix $n\ge1$, write $k=k_n$, and let $p$ have law \eqref{law}.
For $a\in\K$, $t>0$ and $d=a(p-1)$ we have
\begin{equation}\label{trunc}
 \Var(d\ind_{\{|d|\le t\}})
 \le \frac{10t}{n}\E\bigl(|d|\ind_{\{|d|>t\}}\bigr)
       +\frac{5t^2\,2^n}{k2^k}.
\end{equation}
\end{lemma}
\begin{proof}
The assertion is immediate for $a=0$ or $|a|>t$, since $|p-1|\ge1$.
Suppose $0<|a|\le t$ and put $U=d\ind_{\{|d|\le t\}}$.
The variable $U+a$ vanishes for $p=0$, equals $ap$ when $|d|\le t$,
and equals $a$ otherwise. Consequently
\begin{align*}
 \Var(U)&\le\E|U+a|^2\\
 &\le\frac{|a|^2}{k}
   \left(\sum_{\substack{1\le j\le k\\2^j\le1+t/|a|}}2^j
                       +\sum_{j=1}^k2^{-j}\right)
 \le \frac{5t|a|}{k}.
\end{align*}
In the last inequality we used $\sum_{2^j\le b,\,j\ge1}2^j\le2b$
for $b>0$ and $t/|a|\ge1$.
If $|a|\le 2^{n-k}t$, this gives the last term of \eqref{trunc}.
Otherwise $|a|(2^j-1)>t$ for $k-n+1\le j\le k$, and so
\[
 \E\bigl(|d|\ind_{\{|d|>t\}}\bigr)
 \ge \frac{|a|}{k}\sum_{j=k-n+1}^{k}(1-2^{-j})
 \ge \frac{n|a|}{2k}.
\]
This gives the first term.
\end{proof}

\begin{lemma}\label{mass}
For every $\eta>0$ there is $m_0$ such that for every $m\ge m_0$
and $f\in D_m$ there is a measurable set $A$ with
\[
 \mu(A)\le\eta,\qquad
 \int_A |f|\,d\mu\ge \left(\frac12-\eta\right)\norm{f}_1 .
\]
\end{lemma}
\begin{proof}
By homogeneity it suffices to consider $\norm f_1=1$. Write
\[
 f=\sum_{n=m}^b\sum_{i=1}^{N_n}a_{n,i}(p_{n,i}-1),
 \qquad a_{n,i}\in L_1(\F_{n-1}).
\]
Enumerate the pairs $(n,i)$ in this sum in lexicographic order,
writing $(n(l),i(l))$ for the $l$th pair, $1\le l\le L$.
Starting with $\mathcal G_0=\F_{m-1}$, form $\mathcal G_l$ by
adjoining to $\mathcal G_{l-1}$ the digits in the $l$th string.
Write $\E_l=\E(\,\cdot\mid\mathcal G_l)$ and put
\[
 d_l=a_{n(l),i(l)}(p_{n(l),i(l)}-1).
\]
The coefficient is $\mathcal G_{l-1}$-measurable, and the variable
$p_{n(l),i(l)}$ is independent of $\mathcal G_{l-1}$ with mean one.
Thus $\E_{l-1}d_l=0$. Since $d_l$ is $\mathcal G_l$-measurable,
the tower property gives
\[
 M_l:=\E_l f=\sum_{j=1}^l d_j,\qquad M_0=0,\qquad M_L=f .
\]

Fix $R>2$ and put $t=R^2$. Let $\tau$ be the first $l$ for which
$|M_l|>R$, with $\tau=\infty$ if there is no such $l$. Set
$A=\{\tau\le L\}$ and $H_l=\ind_{\{\tau\ge l\}}$. We have
\begin{equation}\label{exit}
 R\mu(A)\le\sum_{l=1}^L\int_{\{\tau=l\}}|M_l|\,d\mu
 \le\int_A |f|\,d\mu\le1 ,
\end{equation}
where the second inequality follows from
$|M_l|\le\E_l|f|$ and $\{\tau=l\}\in\mathcal G_l$.

Decompose each increment as $d_l=U_l+V_l$, where
$U_l=d_l\ind_{\{|d_l|\le t\}}$ and $V_l=d_l\ind_{\{|d_l|>t\}}$.
A jump of size greater than $t$ before or at the stopping time
forces an exit.
If $H_l=1$ and $V_l\ne0$, then
\[
 |M_l|\ge |d_l|-R>R,\qquad
 |M_l|\ge (1-R/t)|d_l|.
\]
Thus $\tau=l$ on this event. In particular, with $c_R=(1-1/R)^{-1}$,
\begin{equation}\label{large}
 B:=\sum_{l=1}^{L}\E(H_l|V_l|)
 \le c_R\sum_{l=1}^{L}\int_{\{\tau=l\}}|M_l|\,d\mu
 \le c_R\int_A |f|\,d\mu .
\end{equation}

We next estimate the centered small increments. Set
\[
 W=\sum_{l=1}^L H_l(U_l-\E_{l-1}U_l).
\]
The summands are martingale differences since $H_l$ is
$\mathcal G_{l-1}$-measurable. They belong to $L_2$ and are
pairwise orthogonal. On each atom of $\mathcal G_{l-1}$ the
coefficient of $d_l$ is constant. Applying Lemma~\ref{cut}
on that atom with $n=n(l)$ gives
\[
 \E_{l-1}|U_l-\E_{l-1}U_l|^2
 \le\frac{10t}{n}\E_{l-1}|V_l|
      +\frac{5t^2\,2^n}{k_n2^{k_n}} .
\]
Multiplying by $H_l$, integrating and summing over $l$, we obtain
\begin{align}
 \norm W_2^2
 &\le \frac{10t}{m}B
        +5t^2\sum_{n=m}^b N_n\frac{2^n}{k_n2^{k_n}}\notag\\
 &\le \frac{10R^2c_R}{m}+5R^4\,2^{1-m}
 =:b_{m,R}^2 .\label{variance}
\end{align}
Here we used \eqref{large}, $N_n=2^{k_n}$ and $2^n/k_n=2^{-n}$.

On $A^c$ all $H_l$ equal one and all $V_l$ vanish. As
$\E_{l-1}U_l=-\E_{l-1}V_l$, it follows on $A^c$ that
\[
 f=W-\sum_{l=1}^L H_l\E_{l-1}V_l .
\]
As $H_l$ is $\mathcal G_{l-1}$-measurable,
\[
 \left\|\sum_{l=1}^L H_l\E_{l-1}V_l\right\|_1
 \le\sum_{l=1}^L\E(H_l\E_{l-1}|V_l|)=B .
\]
Using $\norm W_1\le\norm W_2$ together with \eqref{large}
and \eqref{variance}, we conclude that
\[
 1=\int_A|f|\,d\mu+\int_{A^c}|f|\,d\mu
 \le (1+c_R)\int_A|f|\,d\mu+b_{m,R}.
\]
First choose $R>2$ so large that $1/R\le\eta$ and
$1/(1+c_R)>1/2-\eta$. With $R$ fixed, $b_{m,R}\to0$, so for all sufficiently large $m$,
\[
 \int_A|f|\,d\mu\ge \frac{1-b_{m,R}}{1+c_R}>\frac12-\eta .
\]
By \eqref{exit}, $\mu(A)\le 1/R\le\eta$, as required.
\end{proof}

\section{The Schur property and the quotient map}

\begin{proposition}\label{schur}
Each $Y_m$ has the Schur property.
\end{proposition}
\begin{proof}
Fix $m$. If $Y_m$ fails the Schur property, it contains a normalized
weakly null sequence $(f_j)$. For every fixed $r\ge m$, the map
$P_r=\E(\,\cdot\mid\F_r)$ has finite rank, so
$\norm{P_r f_j}_1\to0$ as $j\to\infty$.
Choose $j_r$ strictly increasing with $\norm{P_r f_{j_r}}_1<1/r$
and $h_r\in D_m$ with $\norm{h_r-f_{j_r}}_1<1/r$. Then
\[
 g_r=h_r-P_rh_r\in D_{r+1},\qquad
 \norm{g_r-f_{j_r}}_1<3/r .
\]
Indeed, $P_r$ keeps exactly the terms through block $r$, and
$\norm{g_r-f_{j_r}}_1\le 2\norm{h_r-f_{j_r}}_1+\norm{P_r f_{j_r}}_1$.
Hence $(g_r)$ is weakly null in $L_1$ and $\norm{g_r}_1\to1$.
By the Dunford--Pettis theorem it is uniformly integrable.
Choose $0<\eta<1/8$ such that
$\sup_r\int_A |g_r|\,d\mu<1/4$ whenever $\mu(A)\le\eta$.
For all sufficiently large $r$, Lemma~\ref{mass} applied to
$g_r\in D_{r+1}$ gives a set $A_r$ of measure at most $\eta$ with
\[
 \int_{A_r}|g_r|\,d\mu
 \ge (1/2-\eta)\norm{g_r}_1>1/4 ,
\]
a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $\eta=\varepsilon/6$ and choose $m$ as in Lemma~\ref{mass}.
Put $Y=Y_m$. Propositions~\ref{rich} and~\ref{schur} give richness and the
Schur property.
Take $s$ with $|s|=1$ almost everywhere. For $f\in D_m$ with
$\norm f_1\le2$, take the set $A$ given by Lemma~\ref{mass}. Then
\begin{align*}
 \norm{s-f}_1
 &\ge\int_A(|f|-1)\,d\mu+\int_{A^c}(1-|f|)\,d\mu\\
 &=1-2\mu(A)+2\int_A |f|\,d\mu-\norm f_1\\
 &\ge 1-2\eta-2\eta\norm f_1\ge1-\varepsilon .
\end{align*}
If $\norm f_1>2$, then $\norm{s-f}_1>1$. Passing to the closure
gives $\norm{q_Ys}\ge1-\varepsilon$.
\end{proof}

\begin{remark}
For a narrow operator $T\colon L_1\to L_1$ over the real field,
\cite[Theorem~2.1]{KKW} implies that the restriction of $T$ to
$L_1(A)$ fails to be bounded below for every $A$ of positive
measure. Rosenthal's theorem \cite[Theorem~1.2]{MP} then gives
PP-narrowness. Consequently, in the real case the quotient
$L_1/Y$ in Theorem~\ref{main} cannot embed isomorphically into
$L_1$. Indeed, composing $q_Y$ with such an embedding would give
a narrow operator on $L_1$ bounded away from zero on all signs
of modulus one.
\end{remark}

\section*{Acknowledgment}
GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to
providing the prompts. The author contributed no original mathematical
work or text.

\end{document}